\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=24mm,bottom=24mm,left=23mm,right=23mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb}

\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{152E42}
\definecolor{sea}{HTML}{016B67}
\definecolor{muted}{HTML}{526778}
\usepackage[colorlinks=true,urlcolor=sea,linkcolor=ink,bookmarksopen=false,pdftitle={Sharp gradient estimates and Liouville growth for biradial p-harmonic functions}]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{1pt}}
\allowdisplaybreaks[2]
\newcommand{\runtitle}{}
\begin{document}
\renewcommand{\runtitle}{Biradial \(p\)-harmonic functions}
\section{\texorpdfstring{Sharp gradient estimates and Liouville growth for biradial \(p\)-harmonic functions}{Sharp gradient estimates and Liouville growth for biradial p-harmonic functions}}
\begin{abstract}
For \(p>2\), we determine the sharp gradient decay at the common center of solutions invariant under independent rotations in two Euclidean blocks of dimensions at least two. An angular shooting equation gives the decay exponent and the exact Liouville growth threshold. On balls of arbitrary center, the best uniform gradient Hölder exponent is the planar exponent of Iwaniec and Manfredi. We also prove the optimal estimate with bounded forcing, regularity of the natural gradient, and uniqueness of the tangent at the optimal centered order (the tangent coefficient may vanish). The sharp gradient estimates extend to functions constant on the fibers determined by radius and a spherical isoparametric angle, including nonhomogeneous foliations.
\end{abstract}

\subsection{1. Results}

Fix \(p>2\) and integers \(a,b\ge2\), and let \(n=a+b\). For \(X\in\mathbb R^a\), \(Y\in\mathbb R^b\), a biradial function has the form

\[
 u(X,Y)=V(x,y),\qquad x=|X|,\quad y=|Y|.
\]

On domains that are not rotation invariant this means that the values agree whenever the two radii agree. Set

\[
 \gamma=\frac{p+\sqrt{p^2+12(p-1)}}{6(p-1)},\qquad
 \lambda=1/\gamma,\qquad p'=p/(p-1).
\]

We use weak solutions and their \(C^1\) representatives. All constants in the estimates below may depend on \(a,b,p\), independently of the ball and its center. Balls denoted by \(B_r\) with no center specified are centered at the origin, unless a common center is indicated.

\textbf{Theorem 1 (the common center).} There is a number \(\beta=\beta(a,b,p)>\gamma\), characterized by the shooting equation (3) below, such that every biradial \(p\)-harmonic function on \(B_{2R}(0)\) satisfies

\[
 \sup_{B_r(0)}|Du|
 \le C\left(\frac rR\right)^\beta
 \frac{\operatorname{osc}_{B_{2R}(0)}u}{R}
 \qquad(0<r\le R). \tag{1}
\]

This exponent is attained by a nonzero global biradial \(p\)-harmonic function homogeneous of degree \(1+\beta\). In particular every nonconstant biradial homogeneous solution of positive degree that is weakly \(p\)-harmonic across the origin has degree at least \(1+\beta\). An entire biradial \(p\)-harmonic function is constant if and only if

\[
 \liminf_{R\to\infty} R^{-1-\beta}\operatorname{osc}_{B_R(0)}u=0.
\]

\textbf{Theorem 2 (all pairs of points).} For every biradial \(p\)-harmonic function in \(B_{2R}(z_0)\), with arbitrary center,

\[
 [Du]_{C^{0,\gamma}(B_R(z_0))}
 \le C R^{-1-\gamma}\operatorname{osc}_{B_{2R}(z_0)}u. \tag{2}
\]

No larger exponent works in this uniform estimate. For biradial weak solutions of \(-\Delta_p u=f\) with bounded \(f\), the corresponding estimate holds with \(\gamma\) replaced by \(\alpha=1/(p-1)\) and with \(C\|f\|_\infty^\alpha\) added to the right side. This exponent is also optimal.

The strict comparison in Theorem 1 covers all ratios of the two block dimensions. The proof first produces a positive homogeneous solution of a dual equation on a quadrant. Its boundary values allow comparison with the stream function of an arbitrary solution. For Theorem 2, the distinction between a finite and a diverging rescaled radius in each block reduces the limiting equations to three cases. We use Oh's axial theorem and planar classification and adapt his two-flux argument {[}1, Theorem 1.1, Lemma 6.2 and §6{]}. The resulting estimates concern the full class of biradial solutions, without a homogeneity assumption.

\subsection{2. A shooting parameter}

Write \(A=a-1\), \(B=b-1\), \(M=A+B\), \(m=p-2\), \(\ell=\pi/2\). In polar coordinates \((x,y)=r(\cos\phi,\sin\phi)\) the weight is \(\omega=x^A y^B=r^M w(\phi)\) with \(w=\cos^A\phi\sin^B\phi\). For \(h>0\) let

\[
 \begin{aligned}
 D(t)&=1+m\sin^2 t,\\
 N_h(\phi,t)&=1+h+m\sin^2t+M\cos^2t\\
 &\quad -(B\cot\phi-A\tan\phi)\sin t\cos t .
 \end{aligned}
\]

Let \(T_{A,B,h}\) be the left solution of \(T'=N_h(\phi,T)/D(T)\) starting at \(T(0)=0\) with \(T(\phi)=O(\phi)\). Define \(h_*\) by

\[
 T_{A,B,h_*}(\ell/2)+T_{B,A,h_*}(\ell/2)=\pi,
 \qquad \beta=\frac{h_*}{p-1}. \tag{3}
\]

We prove existence, uniqueness and \(h_*>(p-1)\gamma\).

For the singular initial condition write \(T(\phi)=\phi v(\phi)\). Taylor expansion gives

\[
 \phi v'=1+h+M-(1+B)v+\phi^2 G(\phi,v,h)
\]

with \(G\) smooth near \((0,v_0,h)\), \(v_0=(1+h+M)/(1+B)\). Equivalently,

\[
 v(\phi)=v_0+\phi^{-1-B}\int_0^\phi s^{B+2}G(s,v(s),h)\,ds.
\]

On a small interval this is a contraction on a fixed closed sup-norm ball about \(v_0\), with Lipschitz constant \(O(\phi_{\max}^2)\). Any bounded solution of the differential equation satisfies the integral equation and tends to \(v_0\). Thus \(T=v_0\phi+O(\phi^3)\), uniquely, with continuous dependence on \(h\). On compact interior intervals the vector field is smooth and bounded for fixed \(h\), so extension to the midpoint is automatic. Each midpoint value increases strictly with \(h\) by the initial slope and strict comparison at any contact, since \(\partial_h(N_h/D)=1/D>0\). The values tend to infinity as \(h\to\infty\), since the solution stays positive by the sign at \(T=0\) and the speed on \([\ell/4,\ell/2]\) tends uniformly to infinity.

\subsubsection{A rational change of angle}

Put \(h=(p-1)\gamma\). Then \(h>1\) and

\[
 m=\frac{(h-1)(3h+1)}{h+1}.
\]

We construct a strict supersolution going from \(0\) to \(\pi\). Introduce \(0<\eta<\ell\) and set

\[
 \begin{aligned}
 s&=\tan^2\eta,\qquad L=A+B+h+1,\\
 U&=A+h+(A+1)s,\qquad Z=B+1+(B+h)s,\\
 \tan\phi&=\tan\eta\,\frac{Z}{U},\qquad
 \overline T(\phi)=\phi+\eta .
 \end{aligned} \tag{4}
\]

The derivative of \(Z/U\) in \(s\) is \((h-1)L/U^2>0\), so (4) defines a smooth increasing angle with the desired endpoints. Let \(S=\sin\overline T\), \(C_0=\cos\overline T\). The identity

\[
 M C_0^2-(B\cot\phi-A\tan\phi)S C_0
 =C_0\left(A\frac{\cos\eta}{\cos\phi}
           -B\frac{\sin\eta}{\sin\phi}\right)
\]

follows from \(\overline T=\phi+\eta\). Therefore the sign of \(D(\overline T)\overline T'-N_h(\phi,\overline T)\) is the sign of

\[
 E=D(\overline T)-\frac{d\phi}{d\eta}
 \left(h+\frac{(U-sZ)(AZ-BU)}{(1+s)UZ}\right).
\]

For the calculation one uses

\[
 \frac{d\phi}{d\eta}=\frac{(1+s)(UZ+2s(h-1)L)}{U^2+sZ^2},
 \qquad S^2=\frac{s(U+Z)^2}{(1+s)(U^2+sZ^2)}.
\]

Using \(U+Z=L(1+s)\) gives

\[
 \begin{aligned}
 &(h+1)(U^2+sZ^2)UZ E\\
 &\quad=2s(h-1)(1+s)L\big(q_0+q_1s+q_2s^2\big),\\
 q_0&=(A+h)\big(Bh(M+h+2)-A\big),\\
 q_1&=2ABhM+2AB(h+1)^2+2hM,\\
 q_2&=(B+h)\big(Ah(M+h+2)-B\big).
 \end{aligned} \tag{5}
\]

All three coefficients are positive since \(A,B\ge1\). Thus \(\overline T'>N_h(\phi,\overline T)/D(\overline T)\) throughout the open interval. This calculation uses only the planar exponent formula.

Although the two initial slopes agree, \(T_{A,B,h}<\overline T\) up to the midpoint. Indeed the derivative in \(t\) of \(N_h/D\) equals \(-B/\phi+O(\phi)\) for \(|t|\le C\phi\) near zero. The positive part of \(T_{A,B,h}-\overline T\) is therefore nonincreasing there and starts at zero. Strictness in the interior follows from the strict differential inequality at any contact. Reflecting by \(\phi\mapsto\ell-\phi\) and \(t\mapsto\pi-t\) gives the same strict supersolution inequality with \(A,B\) interchanged. The reflected angle is \(O(\phi)\) at its left endpoint by (4). Adding the two midpoint inequalities shows that the left side of (3) at \(h=(p-1)\gamma\) is less than \(\pi\). This proves the assertions about \(h_*\).

Use \(T=T_{A,B,h_*}\) on the left and \(T(\phi)=\pi-T_{B,A,h_*}(\ell-\phi)\) on the right. Equation (3) and uniqueness for the interior differential equation glue the two into a smooth interior solution. It satisfies \(0<T<\pi\) throughout, since at each integer multiple of \(\pi\) its derivative is strictly positive, and it starts above zero and ends below \(\pi\) in the open interval. With \(\mu=1+M+h_*\) the endpoint expansions are

\[
 T(\phi)=\frac{\mu}{B+1}\phi+O(\phi^3),\qquad
 \pi-T(\ell-\phi)=\frac{\mu}{A+1}\phi+O(\phi^3).
 \tag{6}
\]

\subsection{3. A positive stream function and exact growth}

Let \(J(v_1,v_2)=(-v_2,v_1)\). In the open quadrant the meridian equation and its stream function \(W\) are

\[
 \operatorname{div}(\omega|\nabla V|^{p-2}\nabla V)=0,
 \qquad \nabla W=\omega|\nabla V|^{p-2}J\nabla V . \tag{7}
\]

The first identity follows from the weak equation by polar integration in the two blocks. On an off-center ball one may use cutoffs in the two angular variables supported near the chosen meridian, with angular integrals one. The angular derivatives of these cutoffs pair to zero with \(Du\). The second identity is possible on a quarter disk by simple connectivity and the first identity. For continuous fields with distributional curl zero one can see path independence by local mollification and integration on triangles.

Write \(\omega_*=\omega^{-1/(p-1)}\). Inverting the relation in (7) gives

\[
 \nabla V=-\omega_*|\nabla W|^{p'-2}J\nabla W,\qquad
 \operatorname{div}(\omega_*|\nabla W|^{p'-2}\nabla W)=0. \tag{8}
\]

The vector expressions involving zero gradients are defined by continuity. Conversely, any solution of the second equation of (8) with continuous gradient gives a meridian potential through its first equation.

\subsubsection{The comparison solution}

With \(T,\mu\) as in (6), define

\[
 q(\phi)=\exp\left(\mu\int_{\ell/2}^\phi \cot T(t)\,dt\right),
 \qquad W_*(r,\phi)=r^\mu q(\phi).
\]

This function is positive in the open quadrant. Equation (6) implies \(q(\phi)\asymp\phi^{B+1}\) near zero and \(q(\ell-\phi)\asymp\phi^{A+1}\) there. In particular \(q\) vanishes on both sides and \(q'=\mu q\cot T\) has orders \(O(\phi^B)\) and \(O((\ell-\phi)^A)\) at the two ends.

To verify the dual equation put \(Q=\mu^2q^2+(q')^2\) and \(w_*=w^{-1/(p-1)}\). The polar equation after removing the radial power is

\[
 (w_*Q^{(p'-2)/2}q')'
 +\mu\left(1+\frac{\mu-1-M}{p-1}\right)
   w_*Q^{(p'-2)/2}q=0.
\]

Indeed \(Q^{1/2}=\mu q/\sin T\). Dividing the left side by \(w_*(\mu q/\sin T)^{p'-1}\) and multiplying by \((p-1)\sin T\) gives

\[
 \mu\cos^2 T+(p-1+h_*)\sin^2 T
 -\frac{w'}w\sin T\cos T-D(T)T',
\]

which vanishes by the phase equation.

Inverting (8) now produces a nonconstant meridian potential \(V_*\). Its gradient has degree \((\mu-1-M)/(p-1)=\beta\). The additive constant may be chosen so that \(V_*\) has degree \(1+\beta\). Explicitly, for this curl-free gradient field \(G\) the potential is \((x,y)\cdot G/(1+\beta)\) by Euler's identity. We have \(|\nabla W_*|\le C r^{\mu-1}w(\phi)\) by the endpoint estimates, hence \(|G|\le Cr^\beta\) up to the sides. The lift to both Euclidean blocks extends locally Lipschitz across the axes. It is weakly \(p\)-harmonic there as well. In fact on deleting \(x<\varepsilon\) and \(y<\varepsilon\) the boundary fluxes against any fixed compactly supported test tend to zero, bounded by \(C(\varepsilon^A+\varepsilon^B)\) from the gradient bound and the angular Jacobians. This proves the claimed attainment.

\subsubsection{Comparison for arbitrary solutions}

Scale to \(R=1\) and put \(K=\sup_{B_{3/2}(0)}|Du|\le C\operatorname{osc}_{B_2(0)}u\), by the interior estimate {[}1, Lemma 2.1{]}. The stream function of \(V\) extends continuously to the closed unit quarter disk since its gradient is bounded on the open quarter disk. It is constant on both sides, with the same constant by continuity at the vertex. This follows also by integrating on segments parallel to each side and using \(|\nabla W|\le K^{p-1}\omega\). Subtract the constant. Integration from the two sides gives

\[
 |W(x,y)|\le C K^{p-1}\min(x^{A+1}y^B,x^A y^{B+1}).
\]

On the circular arc \(r=1\) this is at most \(C K^{p-1}q(\phi)\) by (6). Thus the dual equation implies

\[
 |W(r,\phi)|\le C K^{p-1}r^\mu q(\phi)
 \qquad (0<r<1). \tag{9}
\]

For rigor with the singular weight, test the difference of the two dual equations with \((\pm W-C K^{p-1}W_*-\varepsilon)_+\), which has compact support in the open quarter disk for \(\varepsilon>0\). Strict monotonicity of the flux there gives the comparison, followed by \(\varepsilon\downarrow0\).

The energy identity \(\omega_*|\nabla W|^{p'}=\omega |\nabla V|^p\) follows from (7). A Caccioppoli estimate for \(W\) on quarter disks \(Q_s^+\) yields, for \(0<r<1/2\),

\[
 \begin{aligned}
 \int_{Q_r^+}\omega |\nabla V|^p
 &\le Cr^{-p'}\int_{Q_{2r}^+}\omega_* |W|^{p'}\\
 &\le CK^p r^{2-M/(p-1)+(\mu-1)p'}
 = CK^p r^{n+p\beta}.
 \end{aligned} \tag{10}
\]

For the first bound use a radial cutoff \(\chi\) on \(Q_{2r}^+\) equal to one on \(Q_r^+\) with \(|\nabla\chi|\le C/r\), and test with \(\chi^{p'}\operatorname{sgn}(W)(|W|-\varepsilon)_+\). Its support avoids both sides. Young's inequality absorbs the gradient term on \(\{|W|>\varepsilon\}\) and passage to the limit is valid since the gradient vanishes a.e. on the zero set. For the second bound apply (9). The angular integral is finite, since \(w_*q^{p'}\) has order \(\phi^{B+p'}\) at zero and \((\ell-\phi)^{A+p'}\) at the other end. This argument does not require local integrability of \(\omega_*\) on the closed quadrant.

Polar integration identifies the left side of (10) with a fixed multiple of \(\int_{B_r}|Du|^p\). We use the standard interior bound

\[
 \sup_{B_{r/2}}|Du|\le C\left(\frac1{|B_r|}\int_{B_r}|Du|^p\right)^{1/p}.
\]

For a direct derivation scale to \(r=1\) and put \(H(s)=\sup_{B_s}|Du|\). For \(1/2\le s<t\le1\) the local Hölder estimate {[}1, Lemma 2.1{]} on balls of radius \(t-s\) bounds gradient variation within radius \(\delta(t-s)\) about points of \(B_s\) by \(C\delta^\eta H(t)\) for a fixed \(\eta>0\). Averaging gives \(H(s)\le C_\delta(t-s)^{-n/p}\|Du\|_{L^p(B_1)}+C\delta^\eta H(t)\). Choose \(C\delta^\eta<2^{-1-n/p}\) and iterate on \(s_j=1-2^{-j-1}\), using the local boundedness on the closed ball in our application.

This proves (1) at small radii, and boundedness by \(K\) handles the rest. Scaling back and taking a sequence of outer radii tending to infinity proves the growth assertion of Theorem 1. Conversely the constructed homogeneous solution shows sharpness, and applying (1) to a nonconstant homogeneous solution gives the claimed lower bound on its degree.

\subsection{4. The geometry of blow-ups}

We explain how the possible limits near the two singular sets enter the proof of (2). Suppose that a sequence of scaled biradial functions converges in \(C^1_{\mathrm{loc}}(\mathbb R^n)\) to an entire \(p\)-harmonic function \(H\). The functions are defined on balls tending to all of space and at scale \(s_j\) about \((X_j,Y_j)\) depend only on

\[
 |X+X_j/s_j|,\qquad |Y+Y_j/s_j|.
\]

One can rotate each block before scaling so that \(X_j\) and \(Y_j\) point along their respective first coordinate vectors. Pass to a subsequence on which both scaled radii have limits in \([0,\infty]\).

For a finite limit the corresponding gradient block is radial about the limiting center. This follows by passing to the limit in the vanishing of every tangential derivative away from that center. Spheres in the block are connected, so this gives radial invariance. For an infinite limit the gradient block is parallel to the first coordinate direction, and the function depends on only that coordinate of the block. The reduced function is \(p\)-harmonic in the remaining variables, by testing with products using a unit-integral cutoff in the omitted variables.

Suppose

\[
 \sup_{B_L}|DH|\le C L^\delta\quad(L\ge1),\qquad 0<\delta\le\gamma .
 \tag{11}
\]

There are three cases.

\begin{itemize}
\tightlist
\item
  If both limits are finite, Theorem 1 at the translated common center gives constancy.
\item
  If exactly one limit is finite, the reduced problem is axially symmetric in dimension \(a+1\) or \(b+1\). The strict growth gap and Liouville theorem of {[}1, Theorem 1.1(i)--(ii){]} give affinity. Indeed the growth is \(O(L^{1+\delta})\) and the axial threshold is strictly greater than \(1+\gamma\).
\item
  If both limits are infinite, the reduced function is planar. For \(\delta<\gamma\) it is affine by applying {[}1, Theorem 1.3{]} on disks tending to the whole plane. At \(\delta=\gamma\) the critical planar limit requires an additional argument.
\end{itemize}

No estimate at an intermediate moving axis is assumed here. The finite-radius limits are taken on fixed compact subsets before the growth theorems are applied.

\subsection{5. The planar endpoint at two diverging radii}

We give the argument for (2), specifying the changes needed to {[}1, §6{]}. After scaling the ball, using the classical interior gradient bound, and dividing by a constant, assume \(u\) is \(p\)-harmonic on \(B_2(z_0)\) with \(\sup_{B_{3/2}(z_0)}|Du|\le1\). For \(z\in B_1(z_0)\) and \(0<r\le1/4\) let

\[
 M_z(r)=\sup_{B_r(z)}|Du|,\qquad E_z(r)=r^{-\gamma}M_z(r).
\]

We claim that

\[
 |Du(z)|\le r^\gamma\quad\Longrightarrow\quad E_z(r)\le C. \tag{12}
\]

If this fails, take a sequence with radii \(l_j\) satisfying the hypothesis and \(E_j(l_j)\to\infty\), writing \(M_j,E_j\) for the functions at the chosen points \(z_j=(X_j,Y_j)\). Choose \(r_j\in[l_j,1/4]\) maximizing \(E_j\) there and set \(L_j=E_j(r_j)\). Take \(t_j>r_j\) to be the first radius where \(E_j(t_j)=L_j/2\). This exists for large \(j\) by continuity and \(E_j(1/4)\le4^\gamma\). We have \(t_j\to0\).

At any \(s_j\in[r_j,t_j]\) consider

\[
 H_j(Z)=\frac{u_j(z_j+s_j Z)-u_j(z_j)}{s_j M_j(s_j)} .
\]

Use the block rotations of §4, with the dilated functions defined on expanding balls. Then \(|DH_j(0)|\le2/L_j\), \(\sup_{B_1}|DH_j|=1\), and \(\sup_{B_L}|DH_j|\le 2L^\gamma\) for fixed \(L\ge1\) once \(Ls_j\le1/4\). Interior estimates {[}1, Lemma 2.1{]} give a subsequential limit in \(C^1_{\mathrm{loc}}\), and passing to the weak equation gives an entire \(p\)-harmonic limit. It cannot be affine by the two gradient normalizations. In particular, at \(s_j=t_j\) neither scaled radius can have a bounded subsequence. Otherwise §4 and the strict inequality \(\beta>\gamma\) would give affinity. Thus the smaller radius is eventually positive and

\[
 \frac{t_j}{d_j}\longrightarrow0,
 \qquad d_j=\min(|X_j|,|Y_j|).
 \tag{13}
\]

It follows that every intermediate limit is planar. The meridian disk centered at \(c_j=(|X_j|,|Y_j|)\) of radius \(t_j\) lies strictly in the quadrant. On these disks write \(V_j\) for the meridian profile, which is also defined on the concentric disk of radius \(L t_j\) for any fixed \(L\) and all sufficiently large \(j\). The supremum of \(|\nabla V_j|\) on a concentric disk equals the corresponding \(M_j\), since reduction to the radii is distance nonincreasing and every point of the disk is realized on the fixed meridian with the same displacement. At scale \(s_j\) the normalized restriction to that meridian tends along subsequences to a planar \(p\)-harmonic \(H\) with

\[
 \nabla H(0)=0,\qquad \sup_{D_1}|\nabla H|=1,\qquad
 \sup_{D_L}|\nabla H|\le 2L^\gamma\quad(L\ge1),
\]

where \(D_L\) is a planar disk about zero.

\subsubsection{The two fluxes}

We recall precisely the planar input. For \(e=(\cos\theta,\sin\theta)\), \(e^\perp=Je\), and \(a_1=\cos(2\theta)\), \(a_2=\sin(2\theta)\), set

\[
 K_i(qe)=q^{-\lambda}\left(a_i e+
 \frac{a_i'}{\lambda+1}e^\perp\right),\quad q>0.
\]

Write \(\mathcal F(V;c,s)\) for the vector with components \(\int_{\partial D_s(c)}K_i(\nabla V)\cdot n\,dS\), used only if the gradient is nonzero there. By {[}1, Lemma 6.2 and equation (6.8){]} every such normalized planar limit has

\[
 \min_{\partial D_1}|\nabla H|=\left(\frac{2}{\lambda+1}\right)^\gamma>0,
 \qquad |\mathcal F(H;0,1)|=F_p>0,
\]

where \(F_p\) is independent of the limit. The flux value follows there from the explicit inverse-gradient formula (6.4). This classification concerns the unweighted limits only.

Consequently, uniformly for \(s\in[r_j,t_j]\),

\[
 \begin{aligned}
 \min_{\partial D_s(c_j)}|\nabla V_j|&\ge c_p L_j s^\gamma,\\
 |\mathcal F(V_j;c_j,s)|&=E_j(s)^{-\lambda}(F_p+o(1)).
 \end{aligned} \tag{14}
\]

Indeed, a sequence of offending scales would admit a subsequence with one of the above limits. The scaling factor for the second identity is \(s M_j(s)^{-\lambda}=E_j(s)^{-\lambda}\).

The new drift in the meridian equation is \(b=(A/x,B/y)\). On the annulus of (14), \(|b|\le C/d_j\) and the gradient is nonzero, so the equation is classical by {[}1, Lemma 2.2{]} applied to the lift. The symmetric part of \(DK_i(qe)\) is

\[
 -\frac{\lambda a_i}{p-1}q^{-\lambda-1}
 (I+(p-2)e\otimes e).
\]

This follows by differentiation using \(a_i''=-4a_i\) and \(\lambda^2+p\lambda=3(p-1)\). The contraction of the matrix in parentheses with \(D^2 V_j\) is \(-b\cdot\nabla V_j\). Thus \(|\operatorname{div}K_i(\nabla V_j)|\le C d_j^{-1}|\nabla V_j|^{-\lambda}\). Integration over the annulus gives

\[
 |\mathcal F(V_j;c_j,t_j)-\mathcal F(V_j;c_j,r_j)|
 \le C L_j^{-\lambda}\frac{t_j}{d_j}=o(L_j^{-\lambda}),
\]

since \(\lambda\gamma=1\). But the reverse triangle inequality and (14) give a lower bound \(L_j^{-\lambda}((2^\lambda-1)F_p+o(1))\). This contradiction proves (12).

\subsubsection{Recovering the estimate for arbitrary gradients}

If \(q=|Du(z)|>0\), set \(s=\min(1/4,q^{1/\gamma})\). Then \(M_z(s)\le C q\) by (12) or the normalization. After rescaling by \(s\) in space and \(q\) in gradient, the gradient norm is one at the center and uniformly bounded on the unit ball. Interior Hölder control makes it at least \(1/2\) on a fixed smaller ball. There the usual differentiated uniformly elliptic equation and interior Schauder estimate give a uniform Hessian bound, as in {[}1, Lemma 2.2{]}. Thus for \(|z'-z|\le cs\) the gradient variation is at most \(C q|z'-z|/s\le C|z'-z|^\gamma\), using \(q\le4^\gamma s^\gamma\). For distances between \(cs\) and \(s\) use \(M_z(s)\le Cq\). If \(s<1/4\), for distances between \(s\) and \(1/4\) use (12) at that distance, since then \(q=s^\gamma\). When \(q=0\) use (12) directly. Larger distances are handled by the normalization. This proves (2) after undoing the scaling.

\subsubsection{Sharpness of the uniform exponent}

Take a planar homogeneous \(p\)-harmonic \(v\) of degree \(1+\gamma\) as in {[}1, proof of Theorem 1.3{]}. On \(D_3\) minimize the weighted \(p\)-energy with trace \(v\) and weight \((1+\xi_1/L)^A(1+\xi_2/L)^B\) for \(L>6\). The unique minimizers \(v_L\) converge to \(v\) strongly in \(W^{1,p}\) by uniform convergence of the weights, weak lower semicontinuity, uniqueness of the limiting minimizer, and uniform convexity. Their suprema in absolute value are bounded by the boundary supremum, by truncation. The lifts \(v_L(|X|-L,|Y|-L)\) are \(p\)-harmonic on the inverse image by angular integration. In particular they solve the equation on balls of radius two centered at \((Le_1,Le_1)\), with the first coordinate vector taken in each block. An estimate with any strictly larger uniform exponent would restrict to a uniform gradient estimate on \(D_1\) and pass to \(v\) by compactness. This contradicts its homogeneity and nonzero gradient somewhere on the unit circle. This proves optimality in the class of all centers.

\subsection{6. Bounded forcing}

We give the compactness argument, following the normalization of {[}1, §4{]}, to clarify the role of the exact exponents above. Write \(\alpha=1/(p-1)<\gamma\). Scale and divide by a constant so that \(R=1\), \(\sup_{B_{3/2}(z_0)}|Du|\le1\) and \(\|f\|_\infty\le1\). This normalization follows from {[}1, Lemma 2.1{]}.

If the asserted estimate fails, there exist centers \(z_j\in B_1(z_{0,j})\) and radii \(l_j\downarrow0\) for which

\[
 P_j(r)=\max_{\overline B_r(z_j)}|Du_j-Du_j(z_j)|,\qquad
 l_j^{-\alpha}P_j(l_j)\longrightarrow\infty .
\]

Choose \(r_j\) maximizing \(r^{-\alpha}P_j(r)\) on \([l_j,1/4]\) and let \(m_j=P_j(r_j)\). Then \(r_j\to0\), \(m_j/r_j^\alpha\to\infty\). Define

\[
 H_j(Z)=\frac{u_j(z_j+r_jZ)-u_j(z_j)}{r_j m_j},\quad
 q_j=DH_j(0),\quad v_j(Z)=H_j(Z)-q_j\cdot Z.
\]

We have \(Dv_j(0)=0\), \(\sup_{B_1}|Dv_j|=1\) and \(\sup_{B_L}|Dv_j|\le L^\alpha\) for every fixed \(L\ge1\) and large \(j\). The right side \(g_j(Z)=r_j m_j^{1-p}f_j(z_j+r_j Z)\) in the equation for \(H_j\) has norm at most \(r_j/m_j^{p-1}\to0\).

For bounded \(q_j\), pass to a convergent subsequence and apply {[}1, Lemma 2.1{]} to obtain convergence of \(H_j\) in \(C^1_{\mathrm{loc}}\) to an entire \(p\)-harmonic function satisfying (11) with \(\delta=\alpha\). All alternatives in §4 imply affinity, contradicting the normalization for \(Dv_j\).

If \(|q_j|\to\infty\), pass to \(q_j/|q_j|\to e\). With \(\mathcal A(\xi)=|\xi|^{p-2}\xi\), the normalized flux

\[
 \mathcal A_j(\xi)=\frac{\mathcal A(q_j+\xi)-\mathcal A(q_j)}{|q_j|^{p-2}}
\]

converges in \(C^1\) on each bounded gradient set to \(\xi\mapsto (I+(p-2)e\otimes e)\xi\), and \(-\operatorname{div}\mathcal A_j(Dv_j)=g_j/|q_j|^{p-2}\). For clarity, on each fixed ball \(B_{4L}\) the derivatives \(D\mathcal A_j\) have common ellipticity bounds on the entire gradient range and its convex hull, for large \(j\). Coordinate difference quotients of \(v_j\) solve linear divergence-form equations with these averaged coefficients. The corresponding difference quotient of the right side is the coordinate derivative of its average along the segment, hence a divergence of a uniformly bounded vector field. The linear interior Hölder estimate for such equations, as applied in {[}1, §4, Case 2, following (4.10){]}, gives a uniform Hölder bound for these difference quotients on \(B_{2L}\). Their suprema are bounded by the gradient bound on \(B_{4L}\). Sending the increment to zero gives local \(C^1\) compactness. The limiting function solves the constant-coefficient elliptic equation and grows at most as \((1+|Z|)^{1+\alpha}\). A linear change of coordinates and interior second derivative estimates for harmonic functions show it is affine. This again contradicts the two normalizations on the gradient.

Scaling back proves the forced estimate. The example \(u(Z)=|Z|^{p'}\) has a constant right side and gradient of degree \(\alpha\), so no larger exponent is possible.

\subsection{7. The natural gradient}

A direct consequence of (2) is the biradial form of the natural-gradient estimate in {[}1, Corollary 1.4{]}. Set

\[
 G=|Du|^{(p-2)/2}Du,\qquad \tau=\min(1,p\gamma/2-1)>0.
\]

For biradial \(p\)-harmonic \(u\),

\[
 R\sup_{B_R}|DG|+R^{1+\tau}[DG]_{C^{0,\tau}(B_R)}
 \le C\left(R^{-1}\operatorname{osc}_{B_{2R}}u\right)^{p/2}
\]

on concentric balls, and \(DG=0\) on the critical set. Indeed \(p\gamma/2>1\) since \(X^2+pX-3(p-1)\) is positive at \(p/2\) and has positive root \(1/\gamma\). Normalize \(R=1\) and oscillation one. On a slightly enlarged inner ball we have bounded gradient and bounded \(C^{0,\gamma}\) seminorm by (2) and a covering by smaller balls. At a critical point \(z\), \(G(z+H)=O(|H|^{p\gamma/2})\), proving differentiability there with derivative zero. Elsewhere put \(s=c|Du(z)|^{1/\gamma}\) with \(c\) small enough for the gradient norm to be comparable to \(|Du(z)|\) throughout \(B_{2s}(z)\). Rescaling by \(s\) and normalizing the gradient, the differentiated uniformly elliptic equations give bounded derivatives through order three in the smaller ball by interior Schauder estimates, as in {[}1, Lemma 2.2{]}. Thus \(|DG(z)|\le Cs^\tau\) and \(\sup_{B_s(z)}|D^2G|\le Cs^{\tau-1}\). For two points choose the larger corresponding \(s\), taking zero at critical points. If the separation is below \(s\), use the second derivative bound. Otherwise use the two first derivative bounds. This proves the estimate.

\subsection{8. Optional extension of the angular comparison to real multiplicities}

The shooting assertion in §2 holds for arbitrary real \(A,B\ge0\) with \(A+B>0\). We include the algebra separately because (5) already proves all physical cases needed in Theorems 1 and 2. For \(A=0\) the strict gap for the first even axial mode is known from {[}1, Theorem 1.1(i){]}.

By reflection take \(A\le B\). Write \(b_0=B-A\), \(d=b_0(3h+1)+3h(h+1)\), \(c=d+2b_0\). In (4) replace \(U,Z\) by

\[
 U=d(A+h)+c(A+1)s,\qquad Z=d(B+1)+c(B+h)s.
\]

The slope ratio \(Z/U\) is strictly increasing. Its derivative is \(cd(h-1)L/U^2\). The expression for \(E\) remains valid and we obtain

\[
 \begin{aligned}
 P&=(1+s)(h+1)(U^2+sZ^2)UZ E\\
  &=(h+1)(1+s)\big[(U^2+sZ^2)UZ\\
  &\qquad -(UZ+2scd(h-1)L)\big(h(1+s)UZ+(U-sZ)(AZ-BU)\big)\big]\\
  &\qquad +(h-1)(3h+1)s(U+Z)^2 UZ .
 \end{aligned}
\]

Setting \(u_0=h-1\), the polynomial \(P/(s u_0 L)\) in \(A,b_0,u_0,s\) has 992 nonzero coefficients, all positive, including \(5184\) for both \(A\) and \(b_0\) alone. The following exact integer computation verifies the expansion.

\begin{verbatim}
from sympy import symbols, Poly, ZZ
vars = symbols("a b u s")
A,b,u,s = [Poly(x,*vars,domain=ZZ) for x in vars]
B,h = A+b,u+1
L = A+B+h+1
d = b*(3*h+1)+3*h*(h+1)
c = d+2*b
U,Z = d*(A+h)+c*(A+1)*s, d*(B+1)+c*(B+h)*s
T = h*(1+s)*U*Z+(U-s*Z)*(A*Z-B*U)
P = (h+1)*(1+s)*((U**2+s*Z**2)*U*Z-(U*Z+2*s*c*d*u*L)*T)
P += u*(3*h+1)*s*(U+Z)**2*U*Z
F = P.exquo(s*u*L)
assert len(F.terms()) == 992 and min(F.coeffs()) == 162
assert F.coeff_monomial(vars[0]) == F.coeff_monomial(vars[1]) == 5184
\end{verbatim}

This proves \(E>0\). At a regular end with zero multiplicity ordinary Lipschitz comparison replaces the singular initial argument. The rest of the shooting proof applies unchanged. This extension concerns the angular equation, with no assertion about arbitrary weighted weak solutions in nonintegral dimensions.

\subsection{9. Relation to prior work and limits}

The strict inequality in (5) replaces dimension-ratio restrictions in an earlier two-angle comparison. The stream comparison then gives the exact optimal centered decay for nonhomogeneous solutions. The uniform estimate uses the planar endpoint argument of {[}1{]}. In particular, its critical-flux computation is an existing input. The two-weight meridian equation does not follow directly from the one-weight hypothesis of {[}1, Theorem 6.1{]}. The additional steps are to exclude simultaneous finite radii by Theorem 1, to exclude a single finite radius by the axial result, and to check the two-component drift estimate using (13).

The estimates here impose two independent rotational symmetries. They do not settle the optimal gradient exponent without symmetry for all \(p>2\), nor the classification of every homogeneous mode. The sharpness argument for (2) allows balls away from the common center. The optimal centered exponent is specified by the unique shooting equation, without a closed formula in the block dimensions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  J. Oh, \href{https://arxiv.org/html/2612.09332v3}{Optimal gradient regularity and the \(C^{p'}\)-regularity conjecture under axial symmetry}, arXiv:2612.09332v3, 24 December 2026. Theorems 1.1--1.3, Corollary 1.4, Lemmas 2.1--2.2, §4, Theorem 6.1, Lemma 6.2, equations (6.4), (6.7)--(6.9) and §7.
\item
  J. Oh, \href{https://arxiv.org/pdf/2612.13058v2}{Sharp regularity of \(p\)-harmonic functions near \(p=2\)}, arXiv:2612.13058v2, 23 December 2026, equation (1.2) and Theorem 1.1. The latter treats general solutions in a right neighborhood of two.
\item
  M. Squassina, \href{https://arxiv.org/pdf/2612.48800v1}{Axial \(p\)-harmonic functions and their critical sets}, arXiv:2612.48800v1, 30 December 2026, Theorems 1.2 and 1.4, §6. These axial expansion and centered estimates supply context. We do not assume an analogous expansion at a two-block center.
\end{enumerate}

\clearpage\renewcommand{\runtitle}{18a\quad / \quad Biradial regularity}\phantomsection\label{p18a}
\section{Appendix A. A tangent at the optimal biradial degree}

This appendix uses the notation and results of the main text. Its conclusions are not needed for either of the gradient theorems. We consider integer block dimensions \(a,b\ge2\).

\textbf{Proposition.} Normalize the homogeneous solution \(u_*\) by the stream \(W_*\) of §3 and \(u_*(0)=0\). For biradial \(p\)-harmonic \(u\) on \(B_2(0)\) there exist a unique \(c\in\mathbb R\) and \(\varepsilon=\varepsilon(a,b,p)>0\) such that for \(0<r<1/4\),

\[
 \left\|\frac{u(r\,\cdot)-u(0)}{r^{1+\beta}}-c u_*\right\|_{C^1(\overline B_1)}
 \le C r^\varepsilon\operatorname{osc}_{B_2}u.
\]

The coefficient may vanish. This is a statement at one fixed order, with no classification of the next nonzero order.

\subsection{1. Extremal contact, including on the axes}

Use the stream functions normalized on the axes. Write \(P=W/W_*\) in the quadrant. By (9) of the main text it is bounded. It extends continuously up to the two open axes away from the vertex. For example near \(y=0\), \(x>0\), with \(\mathcal A(z)=|z|^{p-2}z\),

\[
 \frac{W(x,y)}{y^{B+1}}
 =x^A\int_0^1 t^B\,\mathcal A(\nabla V(x,ty))_1\,dt.
 \tag{A}
\]

The corresponding denominator \(W_*/y^{B+1}\) extends to a strictly positive function by (6) and the definition of \(q\). In particular \(Du_*\) does not vanish on that axis. The other axis is identical after exchanging the variables and accounting for orientation. These formulas give uniform convergence of the quotients on closed annular sectors under local \(C^1\) convergence of the lifted potentials.

Suppose \(P\le k\) throughout an open quarter disk, \(k\ne0\), and equality occurs at an interior radius, possibly on an axis. Then \(P\equiv k\) there. The same holds for contact with a lower bound. At an interior contact the gradients of \(W\) and \(kW_*\) agree and are nonzero. Linearizing the difference of (8) near this point gives a uniformly elliptic linear equation, so the strong minimum principle gives local equality. The interior contact set is thus open as well as closed.

For a contact at \((x_0,0)\), (A) implies that \(\nabla V\) agrees there with the gradient of the potential corresponding to \(kW_*\), since the second component vanishes by symmetry and the first flux is strictly monotone. Both lifted gradients are nonzero near this point. The lifted solutions are smooth there by {[}1, Lemma 2.2{]}. In signed meridian coordinates the potentials are even in \(y\). Put \(S=kW_*-W\ge0\). The rescaled stream gradients \(y^{-B}\nabla W\) and \(y^{-B}\nabla(kW_*)\) extend smoothly from above, with first component odd and second even by (7). They coincide at the contact and are nonzero. In a small neighborhood the segments between them stay away from zero. Hence subtracting (8) and integrating the derivative of \(\xi\mapsto|\xi|^{p'-2}\xi\) along these rescaled segments gives

\[
 \operatorname{div}\left(y^{-B}
 \begin{pmatrix} a_0 & b_0 \\ b_0 & c_0\end{pmatrix}
 \nabla S\right)=0 .
\]

The factor \(x^{-A/(p-1)}\) is included in the matrix. The power of \(y\) is \(-B/(p-1)+B(p'-2)=-B\). The matrix is smooth and uniformly positive definite, with even diagonal entries and odd off-diagonal entry.

By (A), \(U=S/y^{B+1}\) extends as a smooth even function. Subscripts after a comma denote derivatives. Substitution gives

\[
 \begin{aligned}
 0={}&a_0 U_{xx}+2b_0 U_{xy}
       +c_0\left(U_{yy}+\frac{B+2}{y}U_y\right)\\
 &+\left(a_{0,x}+b_{0,y}+(B+2)\frac{b_0}{y}\right)U_x
 +(b_{0,x}+c_{0,y})U_y\\
 &+(B+1)\frac{b_{0,x}+c_{0,y}}{y}U .
 \end{aligned} \tag{B}
\]

Lift \(y\) to the radius of \(\mathbb R^{B+3}\). The bracketed second derivatives become its Laplacian. The mixed coefficient becomes the radial vector \(b_0 Y/|Y|\), and the coefficient multiplying \(U_y\) is lifted in the same way. Parity gives smooth coefficients across zero, with bounded lower-order terms. Uniform ellipticity follows from the displayed two-by-two matrix on the radial plane and the scalar \(c_0\) on its orthogonal transverse complement. The nonnegative lift of \(U\) vanishes at the interior contact point. The strong minimum principle implies local equality. For a nonnegative solution one may replace the zeroth-order coefficient by its nonpositive part to obtain a supersolution with the required sign. This gives an interior contact and finishes the proof. The lower-bound case takes the opposite difference.

\subsection{2. Oscillation decreases by a fixed factor}

Define \(I(r)=[m(r),M(r)]\) by the minimum and maximum of \(P\) on the closed circular arc of radius \(r\). The same interval bounds \(P\) throughout the smaller quarter disk by the comparison argument of (9) applied to the two multiples of \(W_*\). Thus the intervals are nested. We claim that some \(0<\theta<1\) depending only on \(a,b,p\) satisfies

\[
 |I(r/2)|\le\theta |I(r)| \qquad (0<r\le1). \tag{C}
\]

Rescale to \(r=1\) and multiply \(W\) by a positive constant so that \(\max(|m(1)|,|M(1)|)=1\), omitting the constant cases. Such a scaling corresponds to multiplying the potential by the positive \((p-1)\)st root. If (C) fails, choose a sequence for which the ratio of interval lengths tends to one. Since \(|W|\le W_*\), (10) and the interior estimates give compactness of the lifted potentials in \(C^1\) on compact subsets of \(B_1\), after fixing their value at the origin. In using (10) on a fixed subdisk close to radius one, use a cutoff supported in the unit disk and equal to one on a slightly larger subdisk. Take subsequences on which both endpoints at radius one converge.

If their limiting separation is positive, both limiting endpoints are attained on the half-radius arc by (A) and nesting. At least one is nonzero, so extremal contact forces constancy, a contradiction.

Otherwise both endpoints converge to \(k=1\) or \(k=-1\). The limit stream equals \(kW_*\) throughout, so the limiting potential has nowhere vanishing gradient on a closed annulus about the half-radius arc. The potentials converge smoothly there on a slightly smaller annulus by interior uniform ellipticity and the differentiated estimates in {[}1, Lemma 2.2{]}. For each member of the sequence set \(S=M(1)W_*-W\). The ordinary interior difference equation and its lifts (B) at the two ends now have uniform ellipticity and bounded coefficients on fixed smaller charts. Indeed the segments of the rescaled gradients used above converge uniformly to nonzero vectors, and the coefficients and their derivatives have uniform bounds by smooth convergence. In the interior \(W_*\) is bounded above and below on compact charts, and in the endpoint charts the same holds for \(W_*/y^{B+1}\) or its counterpart.

Divide the difference by \(|I(1)|\). In ordinary interior charts the normalized difference \(S/|I(1)|\) is bounded by \(W_*\). In lifted charts the normalized function \(U/|I(1)|\) is bounded by the extended quotient \(W_*/y^{B+1}\) or its counterpart. The coefficients have uniform smooth bounds on fixed smaller charts. This follows at the axis by smooth convergence in signed coordinates and parity, since division of a smooth odd function by the radius gives a smooth even function with bounds controlled by one higher derivative. Thus interior Schauder compactness for these linear equations yields convergence on smaller charts along a common subsequence over a finite cover of the arc. The quantities \[
 D_j=\frac{M(1)-P}{|I(1)|}
\] therefore converge uniformly near that arc, with compatible limits on overlaps. The limiting quotient takes values zero and one on the arc by the assumed ratio and nesting. Yet a zero forces local vanishing by the strong minimum principle on the corresponding difference, including in a lifted chart. Hence the zero set on the connected arc is both open and closed, a contradiction. This proves (C).

\subsection{3. From streams to gradients}

Normalize \(\operatorname{osc}_{B_2}u=1\), excluding the trivial constant case. The nested intervals and (C) yield a unique \(k\) with \(|P-k|\le C r^\delta\) on \(Q_r^+\) for some \(\delta>0\). Set \(c=\operatorname{sgn}(k)|k|^{1/(p-1)}\). At scale \(r\), denote the rescaled potential in the proposition by \(v\) and its stream by \(W_r=r^{-\mu}W(r\,\cdot)\). On \(Q_2^+\) the difference \(S=W_r-kW_*\) satisfies \(|S|\le Cr^\delta W_*\), and both lifted gradients are uniformly bounded by (1). In the next calculation \(v,u_*\) also denote their meridian restrictions.

Test the difference of the dual equations by \(\chi^2 S\) with a cutoff supported inside radius two and equal to one up to radius \(3/2\). As in (10) one first truncates \(S\) away from zero on the sides. By (7)--(8) the difference of dual fluxes is \(J\nabla(v-cu_*)\). Consequently its scalar product with \(\nabla S\) is

\[
 \omega\big(\mathcal A(\nabla v)-\mathcal A(c\nabla u_*)\big)
 \cdot\nabla(v-cu_*)\ge c_p\omega|\nabla(v-cu_*)|^p.
\]

The cutoff term is bounded by \(Cr^\delta\) since the dual flux difference equals a rotation of the bounded potential gradient difference and \(W_*\) is integrable. Thus \(\int_{B_{3/2}}|D(v-cu_*)|^p\le Cr^\delta\). Both gradients have a common Hölder bound on \(B_{5/4}\) by {[}1, Lemma 2.1{]}. Averaging over radius \(t<1/4\) around a point of \(B_1\) bounds the gradient difference by \(C(t^\eta+t^{-n/p}r^{\delta/p})\). Taking \(t\) proportional to \(r^{\delta/(n+p\eta)}\) and integrating from zero proves the proposition. Uniqueness of \(c\) follows from \(u_*\ne0\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  J. Oh, \href{https://arxiv.org/html/2612.09332v3}{Optimal gradient regularity and the \(C^{p'}\)-regularity conjecture under axial symmetry}, arXiv:2612.09332v3, Lemmas 2.1--2.2.
\end{enumerate}

\clearpage\renewcommand{\runtitle}{18b\quad / \quad Spherical foliations}\phantomsection\label{p18b}
\section{Appendix B. Extension to spherical isoparametric foliations}

This appendix uses Theorems 1--2 and the notation of the main text. It gives the changes required in the proof when the orbit angle is replaced by a spherical isoparametric angle. In particular the underlying leaves need not be orbits of a group.

\subsection{1. Hypotheses and result}

On \(S^{n-1}\) let \(\phi\) be a continuous surjection to \([0,\ell]\), \(\ell=\pi/g\), smooth away from the two endpoint sets \(F_0,F_1\). Suppose that \(g\ge3\) is an integer, and let \(m_0,m_1\) be positive integers, equal if \(g=3\), with \(M=n-2=g(m_0+m_1)/2\). Assume that \(F_i\) are closed smooth embedded submanifolds of codimension \(m_i+1\), and that on the regular set

\[
 |\nabla_S\phi|=1,\qquad
 \Delta_S\phi=\frac{w'(\phi)}{w(\phi)},\qquad
 w(t)=\sin^{m_0}(gt/2)\cos^{m_1}(gt/2).
\]

The angle \(g^{-1}\arccos(P|_{S^{n-1}})\) of a Cartan--Münzner polynomial of a spherical isoparametric family has these properties. Indeed, taking the restriction \(v=P|_{S^{n-1}}\), one has \(|\nabla_S v|^2=g^2(1-v^2)\) and \(\Delta_S v=g^2(m_1-m_0)/2-g(g+n-2)v\). Substitution gives the two identities. For the geometry see {[}A, Theorems 3.3, 3.5--3.7 and Remark 3.4{]}, with the ambient dimension reindexed.

Set \(\pi(r\xi)=r(\cos\phi(\xi),\sin\phi(\xi))\) and \(\pi(0)=0\). Assume that the solution is constant on the fibers of \(\pi\) in its domain.

\textbf{Theorem.} The conclusions of Theorems 1 and 2 of the main text and its natural-gradient estimate hold with this symmetry. Constants may depend on the fixed foliation. The optimal common-center decay exponent \(\beta\) is given by the same shooting equation on \([0,\ell]\) with left and right multiplicities \(m_0,m_1\), the constant \(M=n-2\) and the drift \(w'/w\).

\subsection{2. Geometry and equation}

The spherical distances to \(F_0,F_1\) are \(\phi,\ell-\phi\). Indeed the unit gradient condition gives the distance lower bounds by integrating along curves. One may first truncate the angle to \([\varepsilon,\ell-\varepsilon]\) to avoid the singular sets. Conversely the integral curves of the unit gradient are unit speed geodesics and reach the two sets at the indicated times. On the cone, distances to the two singular cones \(C_i\) are therefore \(r\sin\phi\) and \(r\sin(\ell-\phi)\), by minimizing over the target radius. The map \(\pi\) is distance nonincreasing by the cosine rule. Through any regular point the radial lines over its normal geodesic give a flat sector isometrically parametrized by the plane sector, and \(\pi\) is the inverse on that section.

In normal geodesic coordinates on the regular sphere, the area element factors as \(w(\phi)\,d\phi\) times a measure on a fixed intermediate leaf. Its logarithmic derivative along the geodesic is \(\Delta_S\phi\). The radial factor in the Euclidean volume element is \(r^{n-1}\). Hence the planar weight relative to ordinary area is \(\omega=r^M w(\phi)\). Locally the weak equation for a profile \(V\) is exactly (7) of the main text on the sector, by testing with a cutoff in the leaf coordinates. Conversely any solution on a regular patch of the sector lifts to a solution on the inverse image by integrating over the leaf variables. The gradient norm of a lift equals \(|\nabla V|\). The geodesic parametrization extends throughout the open sector by the unit speed gradient flow, giving the integral identity for the energy of a lift on centered balls.

\subsection{3. The strict shooting comparison}

The equation is \(T'=N_h(\phi,T)/D(T)\) with \(N_h=1+h+(p-2)\sin^2 T+M\cos^2 T-(w'/w)\sin T\cos T\). At zero the drift is \(m_0/\phi+O(\phi)\) and at the other end its reflection has the analogous expansion. The initial existence argument and strict monotonicity in \(h\) are unchanged.

At \(h=(p-1)\gamma\) put

\[
 P_0(s)=\int_0^s\frac{1+(p-2)\sin^2 v}{1+h+(p-2)\sin^2 v}\,dv.
\]

Then \(P_0(\pi/2)=\pi/4\) by \(4h^2=(1+h)(p-1+h)\) and integration by \(\tan v\). The derivative increases strictly. Define \(Y\in(0,\pi)\) by \(\cot Y=w'/(Mw)\) and let \(\tau\) be the maximum point of \(w\). Writing \(c=(m_0-m_1)/(m_0+m_1)\) gives \(\cot Y=(\cos(g\phi)+c)/\sin(g\phi)\), so \(Y\) increases and

\[
 T_0(s)=Y^{-1}(s)=\frac{s+\arcsin(c\sin s)}g
 \quad (0\le s\le\pi/2),\qquad T_0(\pi/2)=\tau .
\]

For \(c\ge0\) the arcsine term is concave and its final secant slopes do not exceed its full secant slope. For \(c<0\) the term decreases. Thus \(T_0(\pi/2)-T_0(s)\le(\pi/2-s)/2\), since \(g\ge4\) or \(g=3,c=0\). Also \(\tau<\pi/4\). Strict increase of \(P_0'\) gives \(P_0(\pi/2)-P_0(s)>(\pi/2-s)/2\) for \(0<s<\pi/2\). Consequently \(b(\phi)=P_0^{-1}(\phi+\pi/4-\tau)\) exceeds \(Y(\phi)\) before \(\tau\). The extra term \(M\cos b(\cos b-\cot Y\sin b)\) is negative there. Hence \(b\) is a strict supersolution with \(b(0)>0\), and the left shot is strictly below \(\pi/2\) at \(\tau\). Strictness persists to \(\tau\) by ordinary Lipschitz comparison away from zero. Reflection gives the same conclusion for the right shot at that point. Shooting may equivalently be matched at \(\tau\) instead of the midpoint, since any solution matched at one interior point matches at all by uniqueness. This proves \(h_*>(p-1)\gamma\).

The positive stream comparison of §3 now applies with \(\mu=1+M+h_*\). Close to either sector side the weight is comparable to \(r^{M-m_i}\) times the distance to that side raised to \(m_i\). Thus integration from the side on the unit arc gives the needed bound by the distance to power \(m_i+1\). The angular integrability in (10) is identical. In lifting the extremal solution one may first delete a small ball about the vertex, then take tubular neighborhoods of the two smooth cone pieces away from the vertex. Their boundary areas tend to zero because the codimensions are at least two. Finally the flux through the small sphere tends to zero by the centered gradient bound for the constructed solution. This proves the common-center result including attainment.

\subsection{4. Rescaled singular cones}

Here are the details replacing the block-radius argument in §4 of the main text. Keep the foliation fixed in ambient coordinates and use the actual points \(z_j\) as centers before rescaling by \(s_j\). Write \(d_j=\operatorname{dist}(z_j,C_0\cup C_1)\).

If \(z_j/s_j\) stays bounded, take a convergent subsequence. Translation back by the limiting center gives a solution constant on the fibers of \(\pi\), since the scaled domains exhaust space and the translated functions are constant on those fibers wherever defined. The centered theorem applies.

If \(|z_j|/s_j\to\infty\) and \(d_j/s_j\) stays bounded, at most one cone remains at finite distance, by separation of the two compact links. Take a nearest point \(p_j\) on this cone, and pass to limits of \(p_j/|p_j|\), its normal space and \((z_j-p_j)/s_j\), denoted by \(e,N,c\) respectively. In particular \(e\perp N\) and \(c\in N\). The rescaled cone in bounded windows converges smoothly to the affine plane \(N^\perp-c\). Indeed after division by \(|p_j|\) the points lie on a fixed compact smooth link where the local graph bounds in an annulus are uniform. The second derivatives of the rescaled graphs are \(O(s_j/|p_j|)\). In the same tubular charts the gradients of the distances tend away from the limiting plane to \((P_N Z+c)/|P_N Z+c|\), where \(P_N\) is orthogonal projection. At regular points the gradient of a solution lies in the span of the radial direction and the gradient of the distance to this cone. The two limiting directions are orthogonal. Thus the limit depends only on \(e\cdot Z\) and \(|P_N Z+c|\), using connectedness of the normal spheres. It solves the axial problem in dimension \(1+\dim N\) by product tests, and the axial theorem of Oh {[}B, Theorem 1.1{]} applies.

Finally let \(d_j/s_j\to\infty\). The planes spanned by the radial vector and the spherical unit gradient vary by \(O(Ls_j/d_j)\) on every fixed rescaled ball of radius \(L\). To see this, on the unit sphere away from fixed small tubes the derivatives of that plane field are bounded. Inside a tube the distance-gradient description gives the bound by a constant times inverse distance, by the smooth normal projection and differentiation of the normalized displacement vector. Rescaling back gives the stated bound. Thus the limit depends on two fixed coordinates and is planar \(p\)-harmonic.

The normalization argument in §5 of the main text now forces \(t_j/d_j\to0\) for the outer half-maximum radius. On these disks the flat sections realize all meridian displacements and the contraction of \(\pi\) gives equality of gradient suprema. The planar drift is \(\nabla\log\omega\), bounded by \(C/d_j\) on the annulus by the two sine-distance formulas. The flux comparison (14) and the rest of the proof apply without changing the exponent. For sharpness one can take centers tending to infinity along a fixed regular ray. On meridian disks of radius three the weight divided by its central value then converges uniformly to one, and the same weighted minimizers give optimality. Sections 6 and 7 on forcing and the natural gradient require only the three limiting alternatives and the interior estimates already established.

\subsection{Sources and scope}

A. T. E. Cecil and P. J. Ryan, \href{https://arxiv.org/pdf/2411.04231v2}{On the Work of Cartan and Münzner on Isoparametric Hypersurfaces}, arXiv:2411.04231v2, 18 December 2024, Theorems 3.3, 3.5--3.7, equations (38)--(41), Remark 3.4 and §3.4.

B. J. Oh, \href{https://arxiv.org/html/2612.09332v3}{Optimal gradient regularity and the \(C^{p'}\)-regularity conjecture under axial symmetry}, arXiv:2612.09332v3, Theorems 1.1--1.3 and §6, in particular Lemma 6.2 and equation (6.8).

All conclusions require constancy on the specified fibers. The argument does not furnish a reduction to two dimensions for arbitrary solutions.

\par\medskip
\noindent AI tools used: ChatGPT
\end{document}